\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=29mm,right=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Universal quotients and Halmos's third problem},
  pdflang={en},
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Invariant subspaces, inversion and universal operators on Hilbert space},
  pdfkeywords={Halmos's third problem, invariant subspaces, strict contractions, universal operators, quotient operators}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\I}{\mathcal I}
\newcommand{\J}{\mathcal J}
\newcommand{\Pol}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\clspan}{\overline{\operatorname{span}}}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\begin{document}
\lefthyphenmin=2
\righthyphenmin=3
\begin{center}
{\LARGE\bfseries Universal quotients and Halmos's third problem\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}\par}
\vspace{5pt}
{\small
\textsuperscript{1}Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[2pt]
\textsuperscript{2}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\\
Corresponding author: \href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
How large can the invariant subspace lattice of an invertible operator be if its inverse has no nontrivial closed invariant subspace? We construct an invertible operator \(T\) on a separable infinite-dimensional Hilbert space such that \(\sigma(T)\) is the unit circle and \(T^{-1}\) is transitive. There is a single proper invariant subspace \(M\) such that every strict contraction on a separable Hilbert space is unitarily equivalent to a quotient of \(T|_M\). Consequently, every invariant subspace lattice of a separable Hilbert space operator occurs as an interval in \(\Lat(T)\) with upper endpoint \(M\), and the identification preserves the gap metric. Both \(\norm T\) and \(\norm{T^{-1}}\) can be made arbitrarily close to one. We use finite unipotent matrices to prescribe countably many matrix coefficients of the powers of \(T\). On the resulting space \(M\ominus TM\), a sequence of approximate orthogonality relations allows us to construct the quotient maps as coisometries.
\end{abstract}

{\small\noindent\textbf{Acknowledgments.} Daniel Kmita was financed in part by the Coordena\c{c}\~ao de Aperfei\c{c}oamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001. Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par}

\section{Introduction}

Let \(H\) be a separable infinite-dimensional complex Hilbert space. We write \(\Lat(T)\) for the lattice of closed subspaces of \(H\) invariant under \(T\in\B(H)\). Following Halmos, we call \(T\) \emph{transitive} if \(\Lat(T)=\{\{0\},H\}\). Equivalently, every nonzero vector is cyclic for \(T\). In the third of his ten problems, Halmos \cite[Problem~3]{Halmos} asked whether an invertible operator with a nontrivial invariant subspace must have an inverse with the same property.

The distinction between invariance under \(T\) and invariance under \(T^{-1}\) is already visible in the bilateral shift. Multiplication by \(z\) on \(L^2(\T)\) leaves \(H^2\) invariant, whereas multiplication by \(\bar z\) takes the constant function \(1\) out of \(H^2\). Both operators in this example have many invariant subspaces. Lin \cite{Lin} has announced a negative answer to Halmos's question, with an operator whose spectrum is the unit circle. We ask whether a single example can contain the invariant subspace lattice of every operator on a separable Hilbert space.

For \(N\subseteq M\) in \(\Lat(T)\), the operator on \(M/N\) induced by \(T|_M\) is unitarily equivalent to the compression of \(T\) to \(M\ominus N\). A bounded operator \(Q:M\to F\) is a coisometry if \(QQ^*=I_F\). If such a map satisfies \(Q(T|_M)=AQ\), then \(N=\ker Q\) is invariant under \(T\), and \(Q\) induces a unitary equivalence between the quotient operator on \(M/N\) and \(A\).

To see the relevance of quotients, suppose \(L\in\Lat(A)\). Then \(Q^{-1}(L)\) is invariant under \(T\) and lies between \(N\) and \(M\). Every invariant subspace in this interval arises in this way. We will keep both \(T\) and \(M\) fixed and realize each strict contraction by varying the quotient map.

\begin{theorem}\label{thm:main}
For each \(\eps>0\) there exist an invertible operator \(T\in\B(H)\) and a nonzero proper closed \(T\)-invariant subspace \(M\) such that
\begin{equation}\label{eq:main}
 \sigma(T)=\T,\qquad
 \max\{\norm T,\norm{T^{-1}}\}<1+\eps,\qquad
 \Lat(T^{-1})=\{\{0\},H\}.
\end{equation}
For every separable complex Hilbert space \(F\) and every \(A\in\B(F)\) with \(\norm A<1\), there is a coisometry \(Q:M\to F\) satisfying
\begin{equation}\label{eq:cois}
                          Q(T|_M)=AQ .
\end{equation}
In particular, \(\dim(M\ominus TM)=\infty\).
\end{theorem}

Taking \(A=0\) on an infinite-dimensional space gives the last assertion, since \(\ran Q^*\subseteq M\ominus TM\). For arbitrary \(A\) with spectral radius \(r(A)<1\), a change of Hilbert space norm gives a bounded surjection in \eqref{eq:cois}. We give the argument in Section~\ref{sec:consequences}.

For closed subspaces \(L_1,L_2\), their gap is \(\norm{P_{L_1}-P_{L_2}}\), where \(P_L\) is the orthogonal projection onto \(L\). Write \([N,M]_T=\{L\in\Lat(T):N\subseteq L\subseteq M\}\).

\begin{corollary}\label{cor:interval}
Let \(T\) and \(M\) be as in Theorem~\ref{thm:main}. For each bounded operator \(C\) on a separable complex Hilbert space, there exists \(N\subseteq M\) in \(\Lat(T)\) such that \(\Lat(C)\) is isomorphic to \([N,M]_T\). The isomorphism preserves the gap between each pair of subspaces.
\end{corollary}
\begin{proof}
Choose \(\gamma\ne0\) with \(\norm{\gamma C}<1\) and apply the theorem to \(A=\gamma C\). Put \(N=\ker Q\). Since \(\Lat(\gamma C)=\Lat(C)\), the maps
\[
       L\longmapsto Q^{-1}(L)=N\oplus Q^*L,\qquad K\longmapsto QK
\]
are mutually inverse order isomorphisms. Indeed, \(Q\) restricts to a unitary on \(M\ominus N\), and every closed \(K\) between \(N\) and \(M\) splits as \(N\oplus(K\ominus N)\). On \(M\) the projection onto \(Q^{-1}(L)\) is \(P_N+Q^*P_LQ\). Extending by zero on \(M^\perp\) and subtracting two such identities gives the gap assertion.
\end{proof}

\subsection{Earlier results}

Jiang, Fang and Ji \cite{JFJ} obtained positive answers to Halmos's question under spectral hypotheses using Cowen--Douglas theory. Fang, Hou, Jiang and Zhang \cite{FHJZ} reduced the problem to operators in conjugate bi-geometric form and proved the assertion for an upper triangular decomposition with a rank-one off-diagonal entry. Ji, Jiang and Wang \cite{JJW} proved that the inverse of every invertible trace-class perturbation of a subnormal operator has a nontrivial invariant subspace.

The finite-dimensional construction of Claude (Anthropic) \cite{Claude} produces a transitive operator on \(\ell^2\) by coupling copies of cyclic nilpotent matrices. Lin's public formalization \cite{Lin} uses this method to address inversion. Its Hilbert space statement gives an invertible transitive \(S\) with spectrum \(\T\) such that the closed span of the vectors \(S^{-k}x\), \(k\ge1\), has infinite dimension and infinite codimension for some \(x\ne0\). It also specifies which resolvents of \(S\) are transitive. We write \(T=S^{-1}\) throughout. For a cyclic invariant subspace \(L=\clspan\{T^kx:k\ge0\}\), the quotient \(L/TL\) has dimension at most one, irrespective of the codimension of \(L\) in \(H\). Our construction requires infinitely many independent classes in \(M/TM\) and additional control of their images under powers of \(T\) and \(S^*\).

The quotient assertion is related to Rota's model theorem \cite{Rota}. Taking adjoints in \eqref{eq:cois} realizes \(A^*\) as a restriction of \((T|_M)^*\) by means of an isometry. Once \(M\ominus TM\) has infinite dimension, the operator \((T|_M)^*\) is surjective with infinite-dimensional kernel, since \(T|_M\) is bounded below. Caradus's criterion \cite{Caradus} then gives universality up to similarity and a nonzero scalar factor. Theorem~\ref{thm:main} gives unitary equivalence for every prescribed strict contraction, with its original scale. This distinction accounts for the metric assertion in Corollary~\ref{cor:interval}.

\subsection{Proof outline}

We first isolate the property of \(T\) and \(M\) that yields the quotient maps. Put \(E=M\ominus TM\). We seek unit vectors \(z_i\in E\) with
\[
       z_i\rightharpoonup0,\qquad
       \norm{(S^*)^kz_i-T^kz_i}\longrightarrow0\quad(k\ge1).
\]
The maps \(U_k=P_M(S^*)^k|_E\) satisfy \((T|_M)^*U_k=U_{k-1}\) for \(k\ge1\), while \((T|_M)^*U_0=0\). For any fixed \(m\), we can choose an isometry \(W:F\to E\) so that the Gram matrix of \(U_0W,\ldots,U_mW\) is arbitrarily close to the identity. Section~\ref{sec:criterion} uses the convergent series
\[
              V(D)=\sum_{k\ge0} U_k W D(A^*)^k
\]
with this choice of \(W\). It intertwines \(A^*\) and \((T|_M)^*\) for every \(D\in\B(F)\). In the orthogonal shift model the choice \(D=(I-AA^*)^{1/2}\) makes \(V(D)\) isometric. A fixed point argument corrects this choice for the actual Gram matrix.

The rest of the proof constructs \(T\) and \(M\). We impose the identities
\begin{equation}\label{eq:moments}
    \ip{T^k x_i}{y_j}=\delta_{ij}\delta_{k0}
    \qquad(i,j\ge1,\ k\ge0)
\end{equation}
and take \(M\) to be the closed span of the \(T^kx_i\). Section~\ref{sec:moments} supplies finite matrices that approximate a prescribed sequence of moments. Two different exponential weights control the approximation error and the norms of the correcting vectors. This lets the radii in the two norm estimates decrease to one at successive steps.

Sections~\ref{sec:blocks} and~\ref{sec:construction} combine these corrections with the finite block argument of \cite{Claude} and the inverse moment strategy of \cite{Lin}. The delicate point is that a polynomial in \(S\) chosen to separate two vectors at one stage must remain bounded on all later correction blocks. We choose its Taylor coefficients at \(1\) before those blocks are introduced. Section~\ref{sec:limit} proves transitivity, passes \eqref{eq:moments} to the limit and verifies the hypothesis of the quotient criterion. All finite block and approximation arguments needed for the theorem are included below.

All Hilbert spaces are complex. Inner products are linear in the first variable. We use \(\D\) for the open unit disk, \(\T=\partial\D\), and \(\B(K,L)\) for the bounded linear operators from \(K\) to \(L\).

\section{A criterion for unitary equivalence to a quotient}\label{sec:criterion}

Let \(T\in\B(H)\) be invertible, \(S=T^{-1}\), and \(M\in\Lat(T)\). Set \(B=T|_M\) and \(E=M\ominus TM\). The subspace \(TM\) is closed, and \(E=\ker B^*\). For \(k\ge0\), define
\[
                   U_k=P_M(S^*)^k|_E:E\longrightarrow M .
\]
In particular, \(U_0\) is the inclusion. Since \(M^\perp\) is \(T^*\)-invariant, \(P_MT^*P_M=P_MT^*\). Thus
\begin{equation}\label{eq:chain}
               B^*U_0=0,\qquad B^*U_{k+1}=U_k\quad(k\ge0).
\end{equation}
For \(x,y\in E\) and \(l\ge k\), we also have
\begin{equation}\label{eq:tri}
   \ip{U_kx}{T^ly}
       =\ip{x}{S^kT^ly}
       =\ip{x}{T^{l-k}y}
       =\delta_{kl}\ip{x}{y}.
\end{equation}
We use these triangular identities to estimate all entries of a finite Gram matrix.

\begin{proposition}\label{prop:criterion}
Assume that \(r(S)\le1\) and there is a weakly null sequence of unit vectors \(z_i\in E\) such that
\begin{equation}\label{eq:flat}
              \norm{U_kz_i-T^kz_i}\longrightarrow0
                     \qquad\text{for each }k\ge1 .
\end{equation}
For every strict contraction \(A\) on a separable Hilbert space \(F\) there is an isometry \(V:F\to M\) such that \(B^*V=VA^*\).
\end{proposition}

We prove two estimates before constructing \(V\). We may assume \(F\ne\{0\}\).

\begin{lemma}\label{lem:gram}
Under the hypotheses of Proposition~\ref{prop:criterion}, for every \(m\ge1\) and \(\delta>0\) there is an isometry \(W:F\to E\) such that
\begin{equation}\label{eq:gram}
   \norm{W^*U_k^*U_lW-\delta_{kl}I_F}<\delta
                         \qquad(0\le k,l\le m).
\end{equation}
\end{lemma}
\begin{proof}
Fix an orthonormal basis \((e_j)\) of \(F\), with indices starting at \(1\), and put \(C_m=\max_{0\le k\le m}\norm{U_k}\ge1\). Choose orthonormal vectors \(w_j\in E\) inductively so that
\[
          \max_{0\le l\le m}\norm{(U_l-T^l|_E)w_j}
                       <2^{-j}\delta/C_m .
\]
Indeed, the projections of \(z_i\) onto the span of the previously chosen vectors tend to zero in norm. Removing these projections and normalizing changes \(z_i\) by a quantity tending to zero. The finitely many estimates follow from \eqref{eq:flat}.

Define \(We_j=w_j\). Cauchy--Schwarz applied to the columns gives
\[
     \norm{(U_l-T^l|_E)W}^2
      \le \sum_j\norm{(U_l-T^l|_E)w_j}^2<\delta^2/C_m^2 .
\]
For \(l\ge k\), \eqref{eq:tri} gives \(W^*U_k^*T^lW=\delta_{kl}I_F\). Replacing \(T^lW\) by \(U_lW\) costs less than \(\delta\). The remaining inequalities follow by taking adjoints.
\end{proof}

For \(q=\norm A<1\), we have \(\sum_{k\ge0}q^k\norm{U_k}<\infty\), by the spectral radius formula for \(S\). For an isometry \(W:F\to E\), put
\begin{equation}\label{eq:series}
    V_W(D)=\sum_{k\ge0}U_k W D(A^*)^k,\qquad D\in\B(F).
\end{equation}
The series converges in operator norm. Equation~\eqref{eq:chain} gives \(B^*V_W(D)=V_W(D)A^*\). Define a bounded linear map on \(\B(F)\) by
\[
               \mathcal L(Y)=\sum_{k\ge0}A^kY(A^*)^k .
\]
Its inverse is \(\Phi(Y)=Y-AYA^*\), and \(\norm\Phi\le 1+q^2\le2\).

\begin{lemma}\label{lem:error}
Given \(\eta>0\), one may choose \(W\) so that the sesquilinear map
\[
   \mathcal R(C,D)=V_W(C)^*V_W(D)-\mathcal L(C^*D)
\]
satisfies \(\norm{\mathcal R(C,D)}\le\eta\norm C\norm D\) for all \(C,D\in\B(F)\).
\end{lemma}
\begin{proof}
Expanding the products in norm gives
\[
 \mathcal R(C,D)=
 \sum_{k,l\ge0}A^k C^*\big(W^*U_k^*U_lW-\delta_{kl}I_F\big)D(A^*)^l .
\]
After removing the factor \(\norm C\norm D\), the norms of the terms are bounded by
\[
                    q^{k+l}(\norm{U_k}\norm{U_l}+\delta_{kl}).
\]
This majorant is summable and independent of \(W\). First choose \(m\) so that its sum over \(\max(k,l)>m\) is less than \(\eta/2\). Apply Lemma~\ref{lem:gram} with \(\delta<(1-q)^2\eta/2\) to bound the remaining sum.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:criterion}]
Write \(D_0=(I-AA^*)^{1/2}\). Strict contractivity gives \(D_0^{-1}\in\B(F)\), and \(\mathcal L(D_0^2)=I\). For a self-adjoint \(X\in\B(F)\), put
\[
     D_X=D_0+\tfrac12D_0^{-1}X,\qquad
     D_X^*D_X=D_0^2+X+\tfrac14 X D_0^{-2} X .
\]
The order of the factors in \(D_X\) makes the linear term exactly \(X\). Applying \(\Phi\) to the equation \(V_W(D_X)^*V_W(D_X)=I\) shows that it is equivalent to
\begin{equation}\label{eq:fixed}
 X=\mathcal F(X):=-\tfrac14 X D_0^{-2}X
                       -\Phi\big(\mathcal R(D_X,D_X)\big).
\end{equation}
The right-hand side is self-adjoint.

Let \(c=\norm{D_0^{-1}}\ge1\), \(\rho=1/(2c^2)\), and choose \(W\) by Lemma~\ref{lem:error} with \(\eta=\rho/32\). On the closed ball of radius \(\rho\) in the real Banach space of self-adjoint operators we have
\[
     \norm{D_X}\le1+c\rho/2\le5/4,\qquad
     \norm{D_X-D_Y}\le(c/2)\norm{X-Y}.
\]
It follows that
\[
  \norm{\mathcal F(X)}\le c^2\rho^2/4+2\eta(5/4)^2<\rho .
\]
Subtracting the two quadratic terms in \eqref{eq:fixed} and using sesquilinearity for the other two gives
\[
 \norm{\mathcal F(X)-\mathcal F(Y)}
 \le \left(\frac{c^2\rho}{2}+\frac52 c\eta\right)\norm{X-Y}
 \le \left(\frac14+\frac5{128}\right)\norm{X-Y}.
\]
Hence \(\mathcal F\) has a fixed point on this ball. For this \(X\), \(V=V_W(D_X)\) is an isometry. The intertwining identity follows from \eqref{eq:series}.
\end{proof}

\section{Approximation of moments by unipotent matrices}\label{sec:moments}

For \(s>1\) let \(E_s\) be the space of complex sequences \(b=(b_k)_{k\ge0}\) with
\[
                    \norm b_s=\sum_{k\ge0}|b_k|s^{-k}<\infty .
\]
A matrix \(C\) is unipotent if \(C-I\) is nilpotent. In this case both \(C^k\) and \(C^{-k}\) grow at most polynomially in \(k\), so every scalar moment sequence belongs to every \(E_s\).

\begin{lemma}\label{lem:mom}
Let \(1<s<R\), \(0<a<1\), \(b\in E_s\) and \(\eta>0\). There are a unipotent operator \(C\) on a finite-dimensional Hilbert space and vectors \(u,v\) in that space such that
\begin{align}
 \norm C&\le R,\qquad \norm{C^{-1}}\le a^{-1},\qquad
                 \max\{\norm u^2,\norm v^2\}\le\norm b_R,\label{eq:cost}\\
 &\sum_{k\ge0}|b_k-\ip{C^ku}{v}|s^{-k}<\eta .\label{eq:approx}
\end{align}
\end{lemma}

The smaller radius \(s\) gives the stronger norm. In the construction the error at the end of one step must be small in the norm used to bound the new vectors at the next step. The freedom to take \(a\) close to \(1\) will let us control polynomials of \(C^{-1}\).

\begin{proof}
Choose a conformal map \(h\) from \(\D\) onto the vertical strip
\[
            \Omega=\{w\in\C:\log a<\Re w<\log R\}
\]
with \(h(0)=0\). Put \(g=\exp h\). Let \(J_d\) be the compression of multiplication by \(z\) on \(H^2(\D)\) to \(\operatorname{span}\{1,z,\ldots,z^{d-1}\}\). The map \(p\mapsto p(J_d)\) evaluates the Taylor series of \(p\) modulo \(z^d\). In particular, \(C_d=g(J_d)\) is unipotent since \(g(0)=1\), and \(C_d^{-1}=(1/g)(J_d)\). Compressing the two multiplication operators gives
\[
                      \norm{C_d}\le R,\qquad \norm{C_d^{-1}}\le a^{-1}.
\]

Let \(K\) be the closed absolutely convex hull in \(E_s\) of
\[
     \left\{\big(\ip{C_d^ku}{v}\big)_{k\ge0}:
                d\ge1,\ u,v\in\C^d,\ \norm u,\norm v\le1\right\}.
\]
We claim that \(b\in\norm b_R K\). For \(b\ne0\), it suffices by Hahn--Banach separation to show that \(|\ell(b)|\le\norm b_R\) whenever \(\ell\in E_s^*\) and \(\sup_K|\ell|\le1\). Write
\[
 \ell(c)=\sum_{k\ge0}\lambda_k c_k,\qquad
 |\lambda_k|\le\norm\ell s^{-k},\qquad
 f(z)=\sum_{k\ge0}\lambda_k z^k\quad (|z|<s).
\]
For each \(d\), the operator series for \(f(C_d)\) converges in norm by polynomial growth. The hypothesis on \(\ell\) implies
\begin{equation}\label{eq:fd}
       \norm{f(C_d)}
        =\sup_{\norm u,\norm v\le1}
           \left|\ell\left((\ip{C_d^ku}{v})_{k\ge0}\right)\right|\le1 .
\end{equation}

We show that \(f\) extends analytically to \(|z|<R\) with modulus at most one there. Since \(g(0)=1<s\), the germ of \(f\circ g\) at zero is well defined. Its Taylor series modulo \(z^d\) represents \(f(C_d)\). This follows either by composition of power series near zero or by expanding \(f\) at \(1\) and using \((C_d-I)^d=0\). For a polynomial \(p\), the first \(d\) coefficients of the formal product \((f\circ g)p\) have Euclidean norm at most \(\norm p_{H^2}\) by \eqref{eq:fd}. With \(p=1\) this yields a function \(G\in H^2(\D)\) with the prescribed germ. For general \(p\) it gives \(\norm{Gp}_{H^2}\le\norm p_{H^2}\). Density and the reproducing kernels of \(H^2\) now give \(|G|\le1\) on \(\D\).

On the substrip \(\log a<\Re w<\log s\), the identity theorem yields
\[
                         G(h^{-1}(w))=f(e^w),
\]
since both sides agree near zero. The left side is holomorphic on \(\Omega\). Its difference with its translate by \(2\pi i\) vanishes on the substrip, hence on all of \(\Omega\). It therefore defines a single-valued holomorphic function of \(e^w\) on \(a<|z|<R\). This function agrees with \(f\) on the overlap and is bounded there and throughout the annulus by one. The maximum principle gives the same bound on the extended disk. Cauchy's estimates on circles with radii increasing to \(R\) yield \(|\lambda_k|\le R^{-k}\). In particular,
\[
                  |\ell(b)|\le\sum_{k\ge0}|b_k|R^{-k}=\norm b_R .
\]

By the claim, approximate \(b\) in \(E_s\) within \(\eta\) by a finite sum of the indicated moment sequences with coefficients \(\gamma_j\) satisfying \(\sum_j|\gamma_j|\le\norm b_R\). Take the orthogonal direct sum of the corresponding matrices. Multiply both vectors in summand \(j\) by \(\sqrt{|\gamma_j|}\) and the first vector also by the phase of \(\gamma_j\), omitting zero terms. The resulting vectors and matrix satisfy \eqref{eq:cost} and \eqref{eq:approx}. For \(b=0\) use \(C=I\) and zero vectors.
\end{proof}

\section{Cyclic nilpotent blocks and polynomial representatives}\label{sec:blocks}

If \(t\) is a cyclic nilpotent on a \(d\)-dimensional space \(K\), then \(e,te,\ldots,t^{d-1}e\) is a basis for any cyclic vector \(e\). Put
\[
       \I(t)=t^2\C[t],\qquad \J(t)=\{A\in\I(t):\norm A\le1\}.
\]
For \(0\ne v\in\ran t^k\setminus\ran t^{k+1}\), write \(v=t^kp(t)e\) with \(p(0)\ne0\). The matrix \(p(t)\) has an inverse in \(\C[t]\). Hence
\begin{equation}\label{eq:flag}
       \C[t]v=\ran t^k,\qquad \I(t)v=\ran t^{k+2},\qquad
                     \ker t^k=\ran t^{d-k}.
\end{equation}

The next lemma adapts the multiplier and coupling lemmas of \cite{Claude}. We allow an arbitrary norm for \(t\) and give a direct construction of the scalar multipliers. In the orthogonal sum \(K^D\) we number the coordinates from \(0\) to \(D-1\), and denote by \([b]_j\) the vector with entry \(b\) in coordinate \(j\) and zeros elsewhere.

\begin{lemma}\label{lem:couple}
Let \(t\) be as above. For every \(\tau_0>0\) there exist \(D\ge 2d+1\) and a cyclic nilpotent \(N\) on \(K^D\) such that \(\norm{N-t^{\oplus D}}<\tau_0\) and the following hold.
\begin{enumerate}
\item[(i)] If \(v_0\ne0\) and \(w_{D-1}\ne0\), some \(G\in\J(N)\) satisfies \(\ip{Gv}{w}\ne0\).
\item[(ii)] For each \(A_-,A_+\in\J(t)\) there is a \(G\in\J(N)\) with
\[
              \norm{G-\diag(A_-,0,\ldots,0,A_+)}<\tau_0 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Choose \(0<\tau<\min(1,\tau_0)\), to be decreased as needed. We first find numbers \(u_0=-1,\ u_{D-1}=1\) and \(|u_j|\le\tau\) for \(0<j<D-1\) such that
\begin{equation}\label{eq:prod}
                     \prod_{j=0}^{D-1}(1-u_j z)\equiv1\pmod {z^d}.
\end{equation}
Start with \(1-z^2\). For \(k=1,\ldots,d-1\) in order, let \(c_k\) be the current coefficient of \(z^k\) and multiply the current polynomial by \((1-c_kz^k/m)^m\). This cancels \(c_k\) without changing earlier coefficients. For large enough \(m\), each new linear factor \(1-uz\) has \(|u|=(|c_k|/m)^{1/k}\le\tau\). Omit trivial factors and then insert as many \(u_j=0\) as needed to have \(D\ge2d+1\).

On \(K^D\) define \(X=t^{\oplus D}\) and
\[
                 (Yv)_j=u_jtv_j+\tau v_{j-1},\qquad v_{-1}=0.
\]
Then \(XY=YX\). Acting on a vector whose entries of index \(<j\) vanish, \(Y-u_jX\) also annihilates the entry of index \(j\). It follows that \(\prod_j(Y-u_jX)=0\). Expanding the product and using \eqref{eq:prod} together with \(X^d=0\) gives \(Y^D=0\).

Fix a cyclic vector \(e\) for \(t\). The vectors
\[
              g_{ij}=X^iY^j[e]_0,\qquad 0\le i<d,\quad 0\le j<D,
\]
form a basis. Indeed, \(g_{ij}\) has zero coordinates above \(j\), and its \(j\)-th coordinate is \(\tau^jt^ie\). With \(g_{0,D}=0\), define
\[
 N g_{ij}=g_{i+1,j}\quad(i<d-1),\qquad
 N g_{d-1,j}=\lambda g_{0,j+1}.
\]
For every \(\lambda>0\) this is one nilpotent chain and \(N^d=\lambda Y\). The basis was fixed before \(\lambda\) was chosen. Since \(Xg_{d-1,j}=0\) and \(Xg_{ij}=g_{i+1,j}\) for \(i<d-1\), we can choose \(\lambda\) so small that \(\norm{N-X}<\tau\).

The first coordinate of \(Y^dv\) is zero, and \(Y^d[b]_{D-1}=0\) for every \(b\in K\). Thus \(\ran N^{d^2}\) has zero first coordinate and the last copy of \(K\) lies in \(\ker N^{d^2}=\ran N^{dD-d^2}\). If \(v_0\ne0\), its index \(k\) in the flag \eqref{eq:flag} for \(N\) satisfies \(k<d^2\). Since \(k+2\le dD-d^2\), the subspace \(\I(N)v\) contains the last copy of \(K\). Choose a matrix in \(\I(N)\) taking \(v\) to \([w_{D-1}]_{D-1}\), and normalize it. This proves (i).

For (ii), let \(P_-,P_+\) project onto the first and last copies, respectively, and set \(Z=X(P_+-P_-)\). We have
\[
 \norm{Y-Z}\le\tau(1+\norm t),\qquad
 \tfrac12(Z^2\pm XZ)=X^2P_\pm .
\]
Since \(Y=\lambda^{-1}N^d\), both \(W_\pm=(Y^2\pm NY)/2\) belong to \(\I(N)\). The preceding bounds give
\[
           \norm{W_\pm-X^2P_\pm}\longrightarrow0\quad(\tau\downarrow0)
\]
uniformly in the number of copies, since \(\norm{X},\norm{Y},\norm{N}\le1+\norm t\). Write \(A_\pm=t^2p_\pm(t)\) with degrees less than \(d-2\), using zero polynomials if \(d\le2\). The coefficients are bounded uniformly for \(A_\pm\in\J(t)\) by finite dimensionality and linear independence of \(t^2,\ldots,t^{d-1}\). Consequently
\[
             G_0=p_-(N)W_-+p_+(N)W_+
\]
approximates the required diagonal matrix uniformly as \(\tau\downarrow0\). Replacing \(G_0\) by \(G_0/\max(1,\norm{G_0})\) at most doubles the error, since the diagonal has norm at most one. This gives (ii) for sufficiently small \(\tau\).
\end{proof}

We next choose polynomials representing the elements of \(\J(t)\) at \(I+t\). Later we will add direct summands with norms arbitrarily close to one. The representatives must be small on every such summand, independently of its dimension.

\begin{lemma}\label{lem:represent}
Given \(t\) as above and \(\beta>0\), there are \(\theta>0\) and a compact family \(\Pol=\{q_A:A\in\J(t)\}\) of polynomials of bounded degree such that
\begin{equation}\label{eq:rep}
  q_A(I+t)=A,\qquad (z-1)^2\mid q_A(z),\qquad
  \norm{q_A(C)}\le\beta\quad\text{if }\norm C\le1+\theta .
\end{equation}
Here compactness refers to the coefficient vectors. The last estimate holds for operators on any Hilbert space.
\end{lemma}
\begin{proof}
For \(d\le2\) take \(q_0=0\). Otherwise write \(A=\sum_{j=2}^{d-1}a_jt^j\). We prescribe the Taylor coefficients \(a_j\) at \(1\) in increasing order. The polynomial
\[
                       h_{j,m}(z)=\left(\frac{z^m-1}{m}\right)^j
\]
starts with \((z-1)^j\) in its expansion at \(1\), and the sum of the absolute values of its coefficients at \(0\) equals \((2/m)^j\). At step \(j\) the difference between \(a_j\) and the coefficient already obtained is a continuous linear function of \(A\) and is bounded on \(\J(t)\). Multiply \(h_{j,m}\) by this difference, choosing one integer \(m=m_j\) for the whole ball so that the sum of the absolute coefficients of the added polynomial is less than \(\beta/(2d)\).

The resulting \(q_A\) depends continuously on \(A\), has the required Taylor coefficients and vanishes to order at least two at \(1\). Since \(t^d=0\), the first equality in \eqref{eq:rep} follows. Writing \(q_A(z)=\sum_l c_l(A)z^l\), we have \(\sum_l|c_l(A)|\le\beta/2\). By compactness one can take \(\theta>0\) with \(\sum_l|c_l(A)|(1+\theta)^l\le\beta\) simultaneously for all \(A\). This proves the last assertion.
\end{proof}

\section{The finite-dimensional construction}\label{sec:construction}

We construct nested finite-dimensional Hilbert spaces \(H_n\) and mutually inverse unipotent operators \(S_n=I+t_n\) and \(T_n=S_n^{-1}\) on \(H_n\), with \(t_n\) cyclic nilpotent. We record both the vector estimates for \(T_n\) and the polynomial estimates for \(S_n\), since the choices needed for the two estimates occur at different points of each step.

\subsection{Data at one level}

Fix \(0<c<\min(1,\eps/4)\) and set
\[
                R_n=1+c\,2^{-n},\qquad b_n=4^{-n}\qquad(n\ge0).
\]
At level \(n\) we have vectors \(x_{i,n},y_{i,n}\), \(1\le i\le n\), with residual sequences
\[
              b^{ij,n}=\big(\delta_{ij}\delta_{k0}
                       -\ip{T_n^kx_{i,n}}{y_{j,n}}\big)_{k\ge0}.
\]
Our inductive requirement is
\begin{equation}\label{eq:resid}
                      \sum_{i,j=1}^n\norm{b^{ij,n}}_{R_n}<b_n .
\end{equation}
The initial space is \(H_0=\C\), with \(t_0=0\), \(S_0=T_0=I\) and no vectors. The sum in \eqref{eq:resid} is then empty.

Once \(S_n,T_n\) are known, choose an integer \(p_n\ge n+1\) with
\begin{equation}\label{eq:powers}
              \max\{\norm{S_n^{p_n}},\norm{T_n^{p_n}}\}\le R_n^{p_n}.
\end{equation}
This is possible by polynomial growth. Each preceding step \(j\), \(1\le j\le n\), has supplied a positive separation constant \(\mu_j\). Now choose
\begin{equation}\label{eq:budget}
        0<\alpha_{n+1}<2^{-n-4}\min\{c,1,\mu_1,\ldots,\mu_n\},
\end{equation}
omitting the \(\mu_j\) at \(n=0\). Apply Lemma~\ref{lem:represent} to \(t_n\) with \(\beta=\alpha_{n+1}/8\), and denote the resulting family and number by \(\Pol_n\) and \(\theta_n\). Decrease \(\theta_n\) so that \(\theta_n\le R_n-1\) and \(\theta_n\le\theta_j\) for \(j<n\). In particular, for \(\norm C\le1+\theta_n\),
\begin{equation}\label{eq:future}
       \norm{q(C)}\le\alpha_{j+1}/8\le1
                     \qquad(q\in\Pol_j,\ 0\le j\le n).
\end{equation}
For later use let \(\mathcal A_n\) be the union of the \(\Pol_j\) for \(0\le j\le n\) and of the functions \(z,z^{-1},z^{p_j},z^{-p_j}\) for the same indices.

\subsection{Adding the moment corrections}

Apply Lemma~\ref{lem:mom} separately to the \(n^2\) sequences \(b^{ij,n}\) and to the sequence \((\delta_{k0})_{k\ge0}\) for the new pair \((n+1,n+1)\). Use
\[
                R=R_n,\qquad s=R_{n+1},\qquad a=(1+\theta_n)^{-1},
\]
and choose the tolerances with sum less than \(b_{n+1}/2\). All input sequences belong to \(E_s\) because \(T_n\) is unipotent.

Let \(L_{n+1}\) be the orthogonal sum of the spaces so obtained, \(C_{n+1}\) the direct sum of their matrices and \(C=C_{n+1}\) for this step. On the summand indexed by \((i,j)\), assign the first correcting vector to \(u_i\), the second to \(v_j\), and set every other \(u_l,v_h\) equal to zero on that summand. In particular, only the \((i,j)\)-summand contributes to \(\ip{C^ku_i}{v_j}\). The mixed terms with exactly one new index vanish. The cost estimate in Lemma~\ref{lem:mom} gives
\begin{align}
  \norm C&\le R_n,\qquad \norm{C^{-1}}\le1+\theta_n\le R_n,\label{eq:blocknorm}\\
  \max\left\{\sum_{i=1}^n\norm{u_i}^2,\sum_{i=1}^n\norm{v_i}^2\right\}
       &\le b_n,\qquad \max\{\norm{u_{n+1}},\norm{v_{n+1}}\}\le1 .\label{eq:increments}
\end{align}
Indeed, each summand for old indices costs at most \(\norm{b^{ij,n}}_{R_n}\) for each of the two sums. The new diagonal sequence has norm one.

On \(K=H_n\oplus L_{n+1}\), define
\[
 U=S_n\oplus C^{-1},\qquad
 \widetilde x_i=x_{i,n}\oplus u_i,\qquad
 \widetilde y_i=y_{i,n}\oplus v_i ,
\]
with \(x_{n+1,n}=y_{n+1,n}=0\). Since \(U^{-1}=T_n\oplus C\), we have
\begin{equation}\label{eq:before}
 \sum_{i,j=1}^{n+1}\sum_{k\ge0}
   \big|\delta_{ij}\delta_{k0}
             -\ip{U^{-k}\widetilde x_i}{\widetilde y_j}\big|R_{n+1}^{-k}
                    <b_{n+1}/2 .
\end{equation}
The estimate \eqref{eq:increments} uses the norm at \(R_n\), while \eqref{eq:before} uses the stronger norm at \(R_{n+1}\). This is where we need both radii in Lemma~\ref{lem:mom}.

\subsection{Perturbations uniform in the number of copies}

For an integer \(D\ge3\), let \(J:K\to K^D\) be the isometry
\[
                    Jb=2^{-1/2}([b]_0+[b]_{D-1}) .
\]
We will choose \(D\) after specifying a tolerance for perturbing \(U^{\oplus D}\). We explain why the tolerance can be chosen now.

\begin{lemma}\label{lem:uniform}
With the data above, there exists \(\delta>0\) such that, for every \(D\ge3\) and every \(Z\in\B(K^D)\) with \(\norm{Z-U^{\oplus D}}<\delta\), the matrix \(Z\) is invertible and
\begin{align}
       \sup_{f\in\mathcal A_n}\norm{f(Z)-f(U)^{\oplus D}}&<\alpha_{n+1},\label{eq:preserve}\\
 \sum_{i,j=1}^{n+1}\sum_{k\ge0}
   \left|\ip{Z^{-k}J\widetilde x_i}{J\widetilde y_j}
                    -\ip{U^{-k}\widetilde x_i}{\widetilde y_j}\right|R_{n+1}^{-k}
                   &< b_{n+1}/2 .\label{eq:preservemom}
\end{align}
\end{lemma}
\begin{proof}
The norms of \(U^{\oplus D}\) and its inverse are independent of \(D\). For \(\delta<1/(2\norm{U^{-1}})\) the Neumann series gives
\[
       \norm{Z^{-1}}\le2\norm{U^{-1}},\qquad
       \norm{Z^{-1}-(U^{-1})^{\oplus D}}
            \le2\norm{U^{-1}}^2\norm{Z-U^{\oplus D}} .
\]
Telescoping differences of powers proves \eqref{eq:preserve} for sufficiently small \(\delta\), since \(\mathcal A_n\) consists of Laurent polynomials with bounded degrees and uniformly bounded coefficients.

Choose \(1<r<R_{n+1}\). As \(U^{-1}\) is unipotent, choose \(p\ge1\) such that \(\norm{U^{-p}}<r^p\). Decreasing \(\delta\) further gives \(\norm{Z^{-p}}<r^p\), uniformly in \(D\). Writing \(k=lp+j\) with \(0\le j<p\) now gives
\[
              \max\{\norm{Z^{-k}},\norm{U^{-k}}\}\le C_0 r^k,
\]
where \(C_0\) is independent of \(D\). Thus the tail in \eqref{eq:preservemom} is bounded uniformly by a constant times a geometric tail with ratio \(r/R_{n+1}\). The vectors and their number have already been fixed. For the finitely many remaining powers, use \(U^{\oplus D}J=JU\) and the same telescoping bound as before. This proves the lemma.
\end{proof}

\subsection{Coupling and separation}

Approximate \(U-I\) on \(K\) by a cyclic nilpotent \(t\). To do this, fix a Jordan basis of \(U-I\) and map the last vector of each chain except the last to a small nonzero multiple of the first vector of the next chain. In this fixed basis the resulting operators tend in norm to \(U-I\). Choose \(t\) with \(\norm{I+t-U}<\delta/2\). We also require that, for the representative \(q_A\in\Pol_n\) of each \(A\in\J(t_n)\),
\begin{equation}\label{eq:old}
              \norm{q_A(I+t)-(A\oplus0)}<\alpha_{n+1}/4 .
\end{equation}
Indeed, \(q_A(U)=A\oplus q_A(C^{-1})\) differs from \(A\oplus0\) by at most \(\alpha_{n+1}/8\) by \eqref{eq:future}. Uniform continuity for the compact family \(\Pol_n\) gives \eqref{eq:old}.

Apply Lemma~\ref{lem:couple} on \(K\) to \(t\) with \(\tau_0<\min(\delta,\alpha_{n+1})/2\). With the resulting \(D\) and \(N\), set
\[
     H_{n+1}=K^D,\qquad t_{n+1}=N,\qquad
     S_{n+1}=I+N,\qquad T_{n+1}=S_{n+1}^{-1}.
\]
Identify \(H_n\) with \(J(H_n\oplus0)\) and denote by \(J_{n+1}:L_{n+1}\to H_{n+1}\) the isometry \(b\mapsto J(0\oplus b)\). Define
\[
          x_{i,n+1}=J\widetilde x_i,\qquad y_{i,n+1}=J\widetilde y_i .
\]
Since \(\norm{S_{n+1}-U^{\oplus D}}<\delta\), Lemma~\ref{lem:uniform} applies with \(Z=S_{n+1}\). In particular, \eqref{eq:before} and \eqref{eq:preservemom} give \eqref{eq:resid} at level \(n+1\).

Let \(\pi:K\to H_n\) be the first coordinate map. For \(v\in K^D\) put
\[
          V_{n+1}^-v=\sqrt2\,\pi v_0,\qquad
          V_{n+1}^+v=\sqrt2\,\pi v_{D-1}.
\]
The maps \(V_{n+1}^\pm\) fix the embedded \(H_n\) and satisfy
\begin{equation}\label{eq:average}
          \tfrac12\sum_{\pm}\norm{V_{n+1}^\pm v}^2\le\norm v^2 .
\end{equation}
For \(A_-,A_+\in\J(t_n)\) define
\[
 \Delta_{n+1}(A_-,A_+)
          =\tfrac12\sum_{\pm}(V_{n+1}^\pm)^*A_\pm V_{n+1}^\pm .
\]
This operator acts as \(A_-\oplus0\) on the first copy of \(K\), as \(A_+\oplus0\) on the last and as zero elsewhere. We claim that
\begin{equation}\label{eq:split}
       \dist\big(\Delta_{n+1}(A_-,A_+),\J(t_{n+1})\big)<\alpha_{n+1}.
\end{equation}
Indeed, \(q_A(I+t)\in\I(t)\) by divisibility in \eqref{eq:rep}. Normalizing it into \(\J(t)\) at most doubles the error in \eqref{eq:old}. For the two extreme copies the combined error is the maximum of the two errors. Lemma~\ref{lem:couple}(ii) adds less than \(\alpha_{n+1}/2\), proving \eqref{eq:split}.

Finally, for each \(j\ge0\) for which the block has been constructed, set
\[
                  d_j(v,w)=\max_{G\in\J(t_j)}|\ip{Gv}{w}|
                                   \qquad(v,w\in H_j).
\]
Each \(d_j\) is continuous as a maximum over a fixed compact set. By Lemma~\ref{lem:couple}(i), \(d_{n+1}\) is strictly positive on the compact set of pairs satisfying
\[
 \norm v,\norm w\le2,\qquad
      \norm{V_{n+1}^-v}\ge\tfrac12,\qquad \norm{V_{n+1}^+w}\ge\tfrac12 .
\]
This set contains the pair obtained by taking both vectors equal to an embedded unit vector of \(H_n\). Let \(\mu_{n+1}>0\) be the minimum of \(d_{n+1}\) there. This completes the step. In particular, no choice within this step depended on \(\mu_{n+1}\).

\section{Passage to the limit and proof of the main theorem}\label{sec:limit}

Let \(H\) be the completion of the increasing union of the \(H_n\) under the embeddings just defined. This space is separable and infinite-dimensional, since \(\dim H_{n+1}\ge3\dim H_n\). At the end we can transfer the construction by a unitary to any \(H\) as in the theorem. Let \(P_n\) be the orthogonal projection onto \(H_n\). By \eqref{eq:budget},
\begin{equation}\label{eq:tails}
            a_n:=\sum_{m>n}\alpha_m,\qquad a_0<c,\qquad
            a_n<\mu_n/4\quad(n\ge1).
\end{equation}

\subsection{Norm bounds and strong convergence}

For \(f\in\mathcal A_n\), the embedded copies of \(H_n\) and \(L_{n+1}\) reduce the diagonal \(f(U)^{\oplus D}\) in \eqref{eq:preserve}. Indeed, the same operator acts on the two extreme copies of \(K\), and the two summands of \(K\) reduce \(f(U)\). The restrictions are \(f(S_n)\) and \(f(C_{n+1}^{-1})\) under the respective identifications. We therefore have
\begin{align}
 \norm{f(S_{n+1})|_{H_n}-f(S_n)}&\le\alpha_{n+1},\label{eq:rest}\\
 \norm{f(S_{n+1})}&\le
    \max\{\norm{f(S_n)},\norm{f(C_{n+1}^{-1})}\}+\alpha_{n+1}.
       \label{eq:max}
\end{align}
The operators in \eqref{eq:rest} are viewed as maps into \(H_{n+1}\). The same estimate holds with \(f(S_{n+1})^*|_{H_n}\) and \(f(S_n)^*\), by taking adjoints in \eqref{eq:preserve} before restricting.

Apply \eqref{eq:max} with \(f(z)=z,z^{-1}\). By \eqref{eq:blocknorm} we obtain
\[
             \sup_n\max\{\norm{S_n},\norm{T_n}\}
                           \le R_0+a_0<1+\eps .
\]
Extend \(S_n,T_n\) by zero on \(H_n^\perp\). Estimate \eqref{eq:rest} makes both sequences Cauchy on every vector of the dense union. The uniform bounds give strong limits \(S,T\) on \(H\). The same argument for the adjoints gives strong convergence to \(S^*,T^*\). Both products of the extended operators equal \(P_n\), so \(ST=TS=I\).

For each fixed Laurent polynomial \(f\) the zero extensions of \(f(S_m)\) converge strongly to \(f(S)\), since the constant term is extended using \(P_m\) and negative powers are powers of \(T_m\). If \(q\in\Pol_n\), we have \(\norm{q(S_n)}\le1\), and each later block satisfies \(\norm{q(C_m^{-1})}\le1\) by \eqref{eq:future}. Summing \eqref{eq:rest} and iterating \eqref{eq:max} give
\begin{equation}\label{eq:qbound}
      \norm{q(S)|_{H_n}-q(S_n)}\le a_n,\qquad \norm{q(S)}\le1+a_n .
\end{equation}
For \(m>n\), both \(\norm{C_m}\) and \(\norm{C_m^{-1}}\) are at most \(R_n\). The same argument with \eqref{eq:powers} gives
\[
               \max\{\norm{S^{p_n}},\norm{T^{p_n}}\}
                        \le R_n^{p_n}+a_n .
\]
Since \(p_n\to\infty\) and \(R_n\to1\), we have \(r(S),r(T)\le1\). Invertibility and \(S=T^{-1}\) imply \(\sigma(T)\subseteq\T\).

\subsection{Transitivity of the inverse}

\begin{proposition}\label{prop:transitive}
For every pair of nonzero vectors \(\xi,\zeta\in H\) there is a polynomial \(q\) such that \(\ip{q(S)\xi}{\zeta}\ne0\). In particular, \(S\) is transitive.
\end{proposition}
\begin{proof}
Normalize both vectors. Choose \(n\ge1\) such that
\[
      x=P_{n-1}\xi,\qquad y=P_{n-1}\zeta,\qquad
      \norm{\xi-x},\norm{\zeta-y}<1/8 .
\]
For \(N\ge n\), put \(v=P_N\xi\) and \(w=P_N\zeta\). We first give a lower bound for \(d_N(v,w)\) independent of \(N\).

Given \(u,z\in H_j\), choose maximizers for the two terms in the sum below. Multiplying them by suitable unimodular scalars makes both inner products real and nonnegative. Using \eqref{eq:split} at step \(j\) then gives
\begin{equation}\label{eq:recur}
    d_j(u,z)\ge\tfrac12\sum_{\pm}d_{j-1}(V_j^\pm u,V_j^\pm z)
                      -\alpha_j\norm u\norm z .
\end{equation}
For independent equiprobable signs \(\omega_{n+1},\ldots,\omega_N\), let
\[
                V^\omega=V_{n+1}^{\omega_{n+1}}\cdots V_N^{\omega_N}
                         :H_N\longrightarrow H_n ,
\]
with the empty product equal to \(I_{H_n}\). By \eqref{eq:average}, \(\E\norm{V^\omega u}^2\le\norm u^2\), and the same inequality holds for every partial product ending at \(V_N^{\omega_N}\). At each step of \eqref{eq:recur}, Cauchy--Schwarz bounds the expected product of the two norms by \(\norm v\norm w\le1\). Iteration gives
\[
          d_N(v,w)\ge \E\,d_n(V^\omega v,V^\omega w)-a_n .
\]

Since \(V^\omega x=x\), we have
\[
       \E\norm{V^\omega v-x}^2\le\norm{v-x}^2\le\norm{\xi-x}^2<1/64 .
\]
The same estimate holds for \(w,y\). By Chebyshev's inequality, with probability at least \(1/2\), both distances are at most \(1/4\). On this event the two vectors \(V^\omega v,V^\omega w\) have norm at most \(5/4\). Moreover, \(V_n^-x=x\), \(V_n^+y=y\), and \(\norm{V_n^\pm}\le\sqrt2\), so
\[
       \min\{\norm{V_n^-V^\omega v},\norm{V_n^+V^\omega w}\}
                       \ge 7/8-\sqrt2/4>1/2 .
\]
By the choice of \(\mu_n\) and \eqref{eq:tails},
\[
                     d_N(v,w)\ge\mu_n/2-a_n>\mu_n/4 .
\]

Take a maximizer in \(\J(t_N)\) and its representative \(q_N\in\Pol_N\). Estimate \eqref{eq:qbound} yields
\[
 |\ip{q_N(S)\xi}{\zeta}|
    \ge d_N(v,w)-a_N-(1+a_N)(\norm{\xi-v}+\norm{\zeta-w}) .
\]
The right-hand side is positive for large \(N\), since \(n\) was fixed first. Thus no nonzero \(\zeta\) is orthogonal to the polynomial orbit of \(\xi\).
\end{proof}

\subsection{The defect space and the spectrum}

For each \(i\) and \(n\ge i\), \eqref{eq:increments} gives
\[
       \max\{\norm{x_{i,n+1}-x_{i,n}},\norm{y_{i,n+1}-y_{i,n}}\}
                       \le 2^{-n}.
\]
Let \(x_i,y_i\) be the respective limits. For fixed \(i,j,k\) the error in the corresponding moment in \eqref{eq:resid} is bounded by \(R_n^k b_n\) once \(n\ge\max(i,j)\). This tends to zero. Strong convergence of the fixed powers, their uniform bounds and convergence of the vectors prove \eqref{eq:moments}.

Set
\begin{equation}\label{eq:space}
  M=\clspan\{T^kx_i:i\ge1,\ k\ge0\},\qquad E=M\ominus TM .
\end{equation}
Then \(M\) is \(T\)-invariant and \(TM\) is closed. For each \(j\), \eqref{eq:moments} gives \(y_j\perp TM\) and \(\ip{x_i}{y_j}=\delta_{ij}\). Thus the classes \(x_i+TM\) are linearly independent in \(M/TM\), and \(E\) has infinite dimension. In particular, \(M\ne H\), since \(TH=H\).

The same identities determine the spectrum. If \(\sigma(T)\) missed a point of \(\T\), its complement would be connected, since the disk and the exterior could be joined through a gap in the circle. For \(|z|>\norm T\), the Neumann series gives
\[
                      z\ip{(zI-T)^{-1}x_1}{y_1}=1 .
\]
By the identity theorem this would hold throughout the resolvent set, which contains zero. This is impossible. Hence \(\sigma(T)=\T\).

\subsection{Approximate orthogonality on the defect space}

\begin{lemma}\label{lem:defect}
There are unit vectors \(z_i\in E\) such that \(z_i\rightharpoonup0\) and
\[
                \norm{(S^*)^kz_i-T^kz_i}\longrightarrow0
                               \qquad(k\ge1).
\]
\end{lemma}
\begin{proof}
At the step where the index \(i\) is introduced, \(x_{i,i}\) and \(y_{i,i}\) belong to \(J_iL_i\subseteq H_i\ominus H_{i-1}\) and have norm at most one. The increment estimates give
\[
              \norm{x_i-x_{i,i}},\ \norm{y_i-y_{i,i}}\le 2^{1-i}.
\]
As \(\ip{x_i}{y_i}=1\), we obtain \(\norm{x_i},\norm{y_i}\to1\) and
\(\norm{x_i-y_i}^2=\norm{x_i}^2+\norm{y_i}^2-2\to0\).
Since \(y_i\perp TM\), the vector \(P_My_i\) belongs to \(E\), and its inner product with \(x_i\) is one. Thus \(z_i=P_My_i/\norm{P_My_i}\) is well defined and \(\norm{z_i-x_{i,i}}\to0\), since \(\norm{P_My_i-x_i}\le\norm{y_i-x_i}\). The orthogonality of \(x_{i,i}\) to \(H_{i-1}\) and density of the union imply \(z_i\rightharpoonup0\).

The reference diagonal at step \(i\) acts on \(J_iL_i\) as \(C_i^{-1}\) for \(S_i\) and as \(C_i\) for \(T_i\). Applying \eqref{eq:preserve} at this step and \eqref{eq:rest} and its adjoint version at all later steps gives
\begin{equation}\label{eq:newblock}
 \max\left\{\norm{TJ_i-J_iC_i},
          \norm{S^*J_i-J_i(C_i^{-1})^*}\right\}
                      \le\alpha_i+a_i .
\end{equation}
For fixed \(k\ge1\), telescoping \eqref{eq:newblock} gives, for example,
\[
  \norm{T^kJ_i-J_iC_i^k}\le k(1+\eps)^{k-1}(\alpha_i+a_i).
\]
The same bound holds for \(\norm{(S^*)^kJ_i-J_i((C_i^{-1})^*)^k}\). Since \(x_{i,i}\in J_iL_i\), \(\norm{x_{i,i}}\le1\) and \(\norm{z_i-x_{i,i}}\to0\), \eqref{eq:blocknorm} yields
\[
       \max\{\norm{T^kz_i},\norm{(S^*)^kz_i}\}
                            \le R_{i-1}^k+o(1).
\]
On the other hand, \(\ip{T^kz_i}{(S^*)^kz_i}=\ip{S^kT^kz_i}{z_i}=1\). Expanding the squared norm of the difference and letting \(i\to\infty\) proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The norm and spectrum assertions were proved above, and Proposition~\ref{prop:transitive} gives transitivity of \(T^{-1}\). For the subspace \(M\) in \eqref{eq:space}, projection onto \(M\) in Lemma~\ref{lem:defect} gives \eqref{eq:flat}, since \(T^kz_i\in M\). Proposition~\ref{prop:criterion} now gives an isometry \(V:F\to M\) satisfying \((T|_M)^*V=VA^*\). Taking \(Q=V^*\) completes the proof.
\end{proof}

\section{Consequences for quotients and resolvents}\label{sec:consequences}

We keep the operator \(T\) and the subspace \(M\) of Theorem~\ref{thm:main}. First we record the similarity statement for the open spectral disk. The proof also gives a bound on the change of norm.

\begin{corollary}\label{cor:similar}
Let \(F\ne\{0\}\) be a separable Hilbert space and let \(A\in\B(F)\) satisfy \(r(A)<1\). There are \(N\in\Lat(T)\), \(N\subseteq M\), and an isomorphism \(X:M/N\to F\) such that
\[
        X(T|_M)_{M/N}=AX,\qquad
        \norm X\norm{X^{-1}}\le
        \left\|\sum_{k\ge0}(A^*)^kA^k\right\|^{1/2},
\]
where \((T|_M)_{M/N}\) denotes the induced operator on \(M/N\).
\end{corollary}
\begin{proof}
The series \(G=\sum_{k\ge0}(A^*)^kA^k\) converges in norm by the spectral radius formula. We have \(G\ge I\) and \(A^*GA=G-I\). Thus \(C=G^{1/2}AG^{-1/2}\) satisfies
\[
                 C^*C=I-G^{-1}\le(1-\norm G^{-1})I .
\]
Apply Theorem~\ref{thm:main} to \(C\), and write \(U:M/N\to F\) for the unitary induced by the resulting coisometry. Then \(X=G^{-1/2}U\) has the required properties, since \(\norm{G^{-1/2}}\le1\).
\end{proof}

The spectrum of the restriction is the full disk even though the spectrum of the original operator is its boundary. The difference can be measured at every interior point.

\begin{corollary}\label{cor:disk}
Let \(B=T|_M\). Then \(\sigma(B)=\overline{\D}\). For every \(\lambda\in\D\), \(B-\lambda I\) is bounded below and
\[
           \dim\big(M\ominus(B-\lambda I)M\big)=\infty .
\]
Moreover, \(\bigcap_{k\ge0}T^kM=\{0\}\) and \(\overline{\bigcup_{k\ge0}T^{-k}M}=H\).
\end{corollary}
\begin{proof}
The operator \(T-\lambda I\) is invertible, so its restriction is bounded below. Apply Theorem~\ref{thm:main} with \(A=\lambda I\) on \(\ell^2\). Then \(Q(B-\lambda I)=0\), so the orthogonal complement of the range contains the infinite-dimensional space \(\ran Q^*\). This puts \(\D\) in \(\sigma(B)\), and \(r(B)\le r(T)=1\) proves the equality. The intersection and the closed union are invariant under \(T^{-1}\), since the subspaces in the first family decrease and those in the second increase. The intersection is contained in \(M\), while the closed union contains \(M\). Transitivity gives the two conclusions.
\end{proof}

Finally, the two components of the resolvent set of \(S=T^{-1}\) have different invariant subspace lattices. This identifies the intervals from Corollary~\ref{cor:interval} for every resolvent in the disk.

\begin{corollary}\label{cor:res}
For \(\lambda\notin\T\),
\[
       \Lat\big((S-\lambda I)^{-1}\big)=
       \begin{cases}
           \Lat(T),&|\lambda|<1,\\
           \{\{0\},H\},&|\lambda|>1 .
       \end{cases}
\]
\end{corollary}
\begin{proof}
Put \(R_\lambda=(S-\lambda I)^{-1}\). For \(\mu\) near \(\lambda\),
\[
                   R_\mu=R_\lambda(I-(\mu-\lambda)R_\lambda)^{-1}
\]
belongs to the norm closure of \(\C[R_\lambda]\) by the Neumann series. By continuity, the reverse inclusion of the two closed unital algebras also holds locally. Hence the lattice is constant on each connected component. In the disk use \(R_0=T\). For large \(|\lambda|\) we have \(\norm{I+\lambda R_\lambda}<1\), so \(R_\lambda^{-1}\) is a norm limit of polynomials in \(R_\lambda\). Every invariant subspace of \(R_\lambda\) is then invariant under \(S=R_\lambda^{-1}+\lambda I\), proving the assertion on the exterior.
\end{proof}

\section*{Statements and Declarations}
\noindent\textbf{Funding.} Daniel Kmita received support from a CAPES scholarship (Brazil). Carlos Lizama received support from ANID through FONDECYT grant 1260057 (Chile).\par
\smallskip
\noindent\textbf{Competing interests.} The authors declare that they have no competing interests.\par
\smallskip
\noindent\textbf{Data availability.} No datasets were generated or analysed in this study.\par
\smallskip

\noindent\textbf{Use of artificial intelligence.} OpenAI's ChatGPT was used to develop the mathematical arguments and to draft and typeset the manuscript.\par

\end{document}